\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{143B53}
\definecolor{sea}{HTML}{006660}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=ink]{hyperref}
\hypersetup{pdftitle={Asymptotic ranks of connected seven-vertex graph tensors},pdfauthor={Klim Rumiantsev},pdfsubject={Tensor rank, finite metric geometry and formal verification}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\rk}{\widetilde R}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\file}[1]{{\small\texttt{#1}}}
\newcommand{\km}{\kappa_{\rm M}}
\newcommand{\kp}{\kappa_{\rm P}}

\newcommand{\g}[1]{\textup{G7.#1}}
\newcommand{\paperdoi}{\quad $\cdot$\quad \href{https://doi.org/10.5281/zenodo.25532143}{doi:10.5281/zenodo.25532143}}
\newcommand{\codedoi}{ (\href{https://doi.org/10.5281/zenodo.25532102}{doi:10.5281/zenodo.25532102})}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{sea}RESEARCH ARTICLE \quad / \quad TENSOR RANK AND METRIC GEOMETRY}
\par\vspace{12pt}
\noindent{\LARGE\bfseries\color{ink}Asymptotic ranks of connected\\[3pt]seven-vertex graph tensors\par}
\vspace{10pt}
\noindent{\large Klim Rumiantsev}\quad
\href{mailto:klim.i.rumyantsev@gmail.com}{\small\texttt{klim.i.rumyantsev@gmail.com}}\par
\noindent{\small December 2026\quad $\cdot$\quad
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\paperdoi}
\par\vspace{6pt}
\begin{abstract}
\noindent We prove in Lean 4 that over every field the asymptotic rank of a connected seven-vertex graph tensor of uniform edge dimension \(n\ge 2\) is \(n^{L(G)}\), where \(L(G)\) is the best rectangular matrix multiplication exponent obtained by grouping the vertices into at most three blocks. We certify the completeness of the 853 isomorphism classes in Tomar's census and determine exactly which metric upper bounds attain this value. The bound over all pseudometrics is sharp for 752 classes. For another 98, imposing Ptolemy's inequality closes a strict gap, while three admit a strict gap even on CAT(0) configurations. For these three we incorporate earlier spectral proofs. The exponents take 34 rational values. We characterize both endpoints by graph structure and give a verified procedure that recovers the entry and an optimal grouping from a labelled graph.
\end{abstract}
\section{The classification}
Each edge of a graph supplies a pair of correlated indices. How much does it cost, in tensor rank, to impose all these correlations simultaneously? Grouping the vertices into two blocks measures the size of a cut. Allowing a third block detects rectangular matrix multiplication. The question here is whether the most expensive such grouping already accounts for the entire asymptotic cost.

Let \(G=(V,E)\) be a finite simple graph and \(K\) a field. For each edge \(ij\), place a copy of \(\sum_{r=1}^n e_r\otimes e_r\) at its endpoints. Take the tensor product over the edges and group all factors incident to the same vertex. Equivalently, writing \(E(v)\) for the incident edges, we have
\[
 T_n(G)=\sum_{\alpha:E\to\{1,\ldots,n\}}\ \bigotimes_{v\in V}
 e_{\alpha|_{E(v)}}\ \in\ \bigotimes_{v\in V} K^{n^{\deg v}}.
\]
Write \(R_K\) for the least number of simple tensors in a sum representing a tensor. In tensor powers we again group copies of the same party. By submultiplicativity,
\[
 \rk_K(T)=\lim_{m\to\infty}R_K(T^{\otimes m})^{1/m}
 =\inf_{m\ge1}R_K(T^{\otimes m})^{1/m},
 \qquad \tau_K(G)=\log_2\rk_K(T_2(G)).
\]

For a map \(\pi:V\to\{0,1,2\}\), let \(x,y,z\) count edges between the color pairs \(01,02,12\), respectively. Write \(a\ge b\ge c\) for their decreasing rearrangement. Define
\begin{equation}\label{omega}
 \omega(x,y,z)=
 \begin{cases}
 (xy+yz+zx)^2/(4xyz), & (a+b)c>ab,\\
 a+b, & (a+b)c\le ab,
 \end{cases}
 \quad L(G)=\max_\pi\omega(x,y,z).
\end{equation}
Empty parts are allowed. The second branch covers every zero denominator.

\begin{theorem}[Seven-vertex formula]\label{main}
For every field \(K\) and every connected simple graph \(G\) on seven vertices,
\[
 \boxed{\quad \tau_K(G)=L(G),\qquad \rk_K(T_n(G))=n^{L(G)}
 \quad(n\in\mathbb N,\ n\ge2).\quad}
\]
There are exactly 853 such graphs up to isomorphism. Each has a unique entry in the accompanying catalog, with an optimal map and the exact exponent.
\end{theorem}

\begin{theorem}[Range and equality cases]\label{ends}
The exponent takes 34 distinct values in \([6,49/4]\). Each endpoint is attained by exactly 13 isomorphism classes.
\begin{enumerate}
\item The value is \(6\) exactly for trees and for seven-edge graphs containing a triangle whose three vertices all have degree at least three.
\item The value is \(49/4\) exactly for graphs containing a spanning \(K_{3,3,1}\) or \(K_{3,2,2}\). Edges inside the parts are allowed.
\end{enumerate}
\end{theorem}

These statements concern asymptotic rank. They leave open how quickly finite tensor powers approach it. Our third result, Theorem~\ref{tri}, describes where metric geometry alone gives the answer. In particular, even the strongest of the three geometric tests considered here can overestimate the true exponent.

\subsection{Relation to previous work}
The three-block method combines the asymptotic spectrum~\cite{strassen}, the geometry of spectral prices~\cite{euclid,code}, rectangular matrix multiplication~\cite{rectangle} and bounds for weighted graph tensors~\cite{zhou1,zhou2,wang}. Tomar developed this method for a large census of graphs~\cite{tomar,census}. We use his numbering \(\g{0},\ldots,\g{852}\), graph representatives and candidate values of \(L\). The list of rational candidates predates this work.

Tomar's Theorem~8.34(iii), version~8, gives the equality for 850 classes under the inputs labelled H1, H3, H5, H6 and H13. His Remark~8.35 discusses the remaining graphs and records the result for \(\g{763}\) and \(\g{764}\) from~\cite{earlier}. The separate proof for \(\g{753}\) in~\cite{single} gives the corresponding conditional census corollary. The scope of the software must be read separately from that of the paper. Tomar's release 2.6 describes a formalization of the earlier 826-case result~\cite{software}.

Here we assemble the necessary all-field inputs, check a common system of metric and quadratic certificates, and import the three earlier exceptional proofs~\cite{earliercode,artifact}. We verify the passage from the finite checks to every labelled graph, including completeness of the isomorphism quotient. We also prove both directions of the geometric classification and identify the extremizers. We specify the versions compared above to delimit these contributions. We make no general priority claim.

\section{From tensors to distances}\label{geometry}
For a pseudometric \(d\) on \(V\), put
\[
 S_G(d)=\sum_{ij\in E}d_{ij},\qquad C(d)=
 4\max_{\lambda_i\ge0,\ \sum_i\lambda_i=1}
                 \sum_{i<j}\lambda_i\lambda_j d_{ij}.
\]
The maximum exists by compactness. Pseudometrics allow distinct points to have zero distance. Taking equal masses on two points gives \(d_{ij}\le C(d)\). Thus \(C(d)=0\) forces \(d=0\). For any of the classes \(\mathcal D\) below, define its bound by
\[
 \kappa_{\mathcal D}(G)=\sup_{d\in\mathcal D,\ C(d)>0} S_G(d)/C(d).
\]
We write \(\km\) for all pseudometrics, \(\kp\) for those satisfying
\begin{equation}\label{pto}
 d_{ij}d_{kl}\le d_{ik}d_{jl}+d_{il}d_{jk}\qquad(i,j,k,l\in V),
\end{equation}
and \(\kappa\) for distances of configurations in \(\cat\) spaces. Points in a configuration may coincide. We use the geodesic nonpositive curvature condition in its triangle comparison form, equivalently the strong convexity inequality for squared distance~\cite{bh}. Such spaces satisfy~\eqref{pto}. Positive rescaling preserves all three classes, so one can instead maximize in the sense of a supremum subject to \(C(d)\le1\).

\begin{proposition}[Tensor inputs]\label{bounds}
For connected \(G\) of order at least two and every field \(K\),
\begin{equation}\label{chain}
 L(G)\le\tau_K(G)\le\kappa(G)\le\kp(G)\le\km(G),
 \qquad \rk_K(T_n(G))=n^{\tau_K(G)}\quad(n\ge2).
\end{equation}
\end{proposition}
\begin{proof}
Grouping parties preserves simplicity of every rank-one summand. Contracting internal wires onto one fixed index leaves a triangle with wire dimensions \(n^x,n^y,n^z\), the rectangular matrix multiplication tensor. Both operations commute with taking powers after regrouping. For three positive parameters the rectangular exponent result~\cite{rectangle,code} gives~\eqref{omega}. If a parameter vanishes, a cut separates the two remaining edge bundles, giving their sum by flattening. Maximizing proves the lower bound.

For the other direction use a spectral point \(F\), a normalized additive and multiplicative monotone under restriction. Its logarithmic price for a binary wire between \(i,j\) is \(d_{ij}\). Multiplicativity gives the edge sum, and spectral duality supplies \(F\) attaining \(\tau_K(G)=S_G(d)\). The wire dimension law gives the second identity in~\eqref{chain}. The geometric realization theorem for spectral prices~\cite{euclid,code,tomar} places the sites in a \(\cat\) space after identifying zero distances.

For nonnegative integers \(w_i\), repeat site \(i\) exactly \(w_i\) times. The complete graph on \(N=\sum_iw_i\) copies has spectral price \(\sum_{i<j}w_iw_jd_{ij}\) under this assignment, since wires within a site have zero price. The complete-graph bound \(N^2/4\) over arbitrary fields~\cite{khor} therefore gives
\begin{equation}\label{mass}
 M_w(d):=\Big(\sum_iw_i\Big)^2-4\sum_{i<j}w_iw_j d_{ij}\ge0 .
\end{equation}
The cases \(N\le1\) are immediate. Scaling and continuity extend the inequality to all nonnegative real weights. This is \(C(d)\le1\), the mass constraint used in the approach of Zhou~\cite{zhou1,zhou2}. Hence the attaining configuration gives the required upper bound. Inclusions of classes give the remaining inequalities.
\end{proof}

The implementation in \file{Census.Base} uses \file{prop\_8\_2} and \file{prop\_8\_4} from Tomar's Lean library. The adapter \file{Inputs.Lower} transfers the rectangular theorem to the tensor convention in that library. The geometric inputs pass through \file{Inputs.Geometry}. The mass proof in \file{Inputs.Mass} uses the complete-graph bound via \file{Inputs.CliqueRank}. This supplies the statements actually needed, without assuming the full list of hypotheses in~\cite{tomar} or transferring the problem to an infinite field.

\begin{theorem}[Sharpness of the relaxations]\label{tri}
Among connected simple graphs with seven vertices the following alternatives are exhaustive and disjoint.
\begin{center}
\begin{tabular}{cll}
\toprule
Type & Equalities and strict inequalities & Classes\\
\midrule
M & \(L=\kappa=\kp=\km\) & 752\\
P & \(L=\kappa=\kp<\km\) & 98\\
X & \(L<\kappa\le\kp\le\km\) & 3\\
\bottomrule
\end{tabular}
\end{center}
Type X consists of \(\g{753},\g{763},\g{764}\). Thus restricting Ptolemaic configurations further to \(\cat\) configurations never changes whether the bound equals \(L\) at this order.
\end{theorem}

We prove the theorem by certificates in Sections~\ref{upper}--\ref{strict} and an exhaustive catalog argument in Section~\ref{cover}. The proof of the geometric statement can be checked without importing the three exceptional tensor upper bounds. In particular we do not infer a strict gap by assuming that one of our searches for an upper bound was exhaustive.

\section{Certificates for 850 upper bounds}\label{upper}
Write \(q\) for the rational value stored in a row. Its seven-digit word, read from vertex zero, has score \(q\) by direct evaluation of~\eqref{omega}. Hence \(q\le L(G)\). In the next two subsections we prove \(S_G(d)\le q\) for the indicated class under the normalization \(C(d)\le1\). Together with~\eqref{chain} this determines both \(L(G)\) and \(\tau_K(G)\) without a separate maximization over colorings.

\subsection{Linear certificates}
Write \(T_{ijk}=d_{ij}+d_{jk}-d_{ik}\). Each certificate gives an integer \(D>0\), integral mass vectors and nonnegative integer multipliers such that
\begin{equation}\label{metric}
 D(q-S_G)=\sum_w u_w M_w+\sum_{ijk}v_{ijk}T_{ijk}
               +r_0+\sum_{i<j}r_{ij}d_{ij}
\end{equation}
with \(r_0,r_{ij}\ge0\). The residuals are obtained by subtracting coefficients. A test of 22 inequalities thus suffices. For example, the elementary bound \(d_{ij}\le1\) comes from masses one at each endpoint and zero elsewhere. Summing this bound proves equality for bipartite graphs by using their bipartition.

\paragraph{A nonintegral example.}
The edges of \(\g{39}\) are \(04,06,15,16,25,36,46,56\), where \(ij\) denotes an unordered pair. The word \(0210201\) has crossing counts \(4,2,2\). Put
\[
 u=(0,1,1,0,0,2,1),\qquad v=(1,0,0,1,1,0,2).
\]
Expansion gives
\[
 8(25/4-S_G)=M_u+M_v+4T_{034}+4T_{126}.
\]
Indeed the two constant terms are \(25\) each. The triangles cancel the contributions at \(03,34,12,26\), leaving coefficient \(-8\) on each edge. This proves \(\tau_K(G)=25/4\) directly. Across all 752 linear certificates the data contain 1,100 mass terms and 8,259 triangle terms.

\subsection{Quadratic certificates}
For the next 98 graphs let \(q=A/B\) in lowest terms, \(B>0\), and set \(Q=A-BS_G\). Assume \(Q<0\). We specify a list of linear forms known to be nonnegative under this assumption,
\[
 1,\quad d_{ij},\quad 1-d_{ij},\quad T_{ijk},\quad M_w,\quad -Q .
\]
We may enlarge this list by the following two operations.

\paragraph{Symmetry.}
Fix an order on the 21 unordered pairs. Replace \(d\) by the lexicographically least list of distances in its orbit under graph automorphisms. This leaves \(Q\), \(C\) and Ptolemy's inequality invariant. If a permutation fixes all earlier pairs and sends the current pair \(e\) to \(f\), then \(d_f-d_e\ge0\). Otherwise its list would be lexicographically smaller. Only permutations with the stated action are used. This argument makes all recorded comparisons valid simultaneously.

\paragraph{Branching.}
For a chosen affine form \(H\), append \(H\) in one child and \(-H\) in the other. The two closed half-spaces cover the parent, including \(H=0\). Continuing down a finite tree reaches a leaf on which all appended forms are nonnegative.

\begin{lemma}[Leaf test]\label{leaf}
Let \(z=(1,d_{01},d_{02},\ldots,d_{56})\) in lexicographic pair order. A leaf is impossible if some positive integer \(D\) satisfies the polynomial identity
\begin{equation}\label{leafid}
 DQ=\sum_s c_s P_s(z),\qquad c_s\in\mathbb N,
\end{equation}
where each \(P_s\) belongs to one of three families.
\begin{enumerate}
\item the product of two available nonnegative linear forms in \(z\),
\item a square \((u\cdot z)^2\) for \(u\in\mathbb Z^{22}\),
\item \(d_{ik}d_{jl}+d_{il}d_{jk}-d_{ij}d_{kl}\) or \(1-d_{ij}d_{kl}\).
\end{enumerate}
\end{lemma}
\begin{proof}
Every term is nonnegative, using~\eqref{pto} and \(0\le d_{ij}\le1\) in the last case. The left side is strictly negative. In particular use of \(-Q\) in a product is licensed by the strict counterexample assumption.
\end{proof}

The 98 trees contain 123 leaves and 29,255 terms. At the pinned revision~\cite{census} the cases come from groups of sizes \(59,1,3,11,24\), including the complement of the seven-cycle and 24 cases unfinished in the older box search. Here all 98 use the same test. Certificates are witnesses to existence, so the correctness of a search heuristic is irrelevant to the deduction.

\subsection{Checking a polynomial with integers}
In the proof object we homogenize constants using \(z_0\). Represent a product \((u\cdot z)(v\cdot z)\) by the symmetric array \(u_iv_j+v_iu_j\), which evaluates to twice the product. The left side of~\eqref{leafid} is treated as a product with \(z_0\). Form the integer residual array \(R\) and encode its entries as
\[
 \sum_{i,j=0}^{21} R_{ij}\,b^{i+22j}.
\]
The verifier checks that the encoded residual vanishes and proves a bound \(\sum|R_{ij}|<b\) for the chosen integer radix \(b>1\). If a nonzero entry existed, divide by the smallest occupied power and reduce modulo \(b\). Its coefficient would be divisible by \(b\) and have absolute value strictly between zero and \(b\), a contradiction. This proves an exact identity over the reals even with signed coefficients. The Lean implementation is in \file{Census.Packing} and \file{Census.Pieces}. A second implementation expands all \(22\cdot23/2=253\) unordered coefficients directly.

\subsection{Four comparisons with earlier bounds}\label{four}
Tomar's Theorem~8.34(ii) states the upper bound for four cases at the level of \(\cat\) configurations. In our calculation all four admit Ptolemaic certificates. The following values and optimal words identify the cases precisely.
\begin{center}
\begin{tabular}{lrrcc}
\toprule
Graph & Edges & \(L\) & Word & Distinct open neighborhoods\\
\midrule
\(\g{30}\)  & 9 & \(169/24\)  & \file{0000211} & 6\\
\(\g{40}\)  & 9 & \(169/24\)  & \file{0000211} & 6\\
\(\g{145}\) &11 & \(49/6\)    & \file{0000121} & 5\\
\(\g{382}\) &10 & \(961/120\) & \file{0001112} & 5\\
\bottomrule
\end{tabular}
\end{center}
For the last two rows one can already use Proposition~7 and Theorem~8 of Wang et al.~\cite{wang}, as discussed in~\cite[Remark 8.35]{tomar}. Vertices with equal open neighborhoods form independent sets. Between two such sets the bipartite graph is complete or empty. Independent uniform representatives thus produce the required pairwise edge distributions, reducing to five active vertices.

For the first two graphs we record a more specific obstruction to this reduction. Both have all six edges incident to vertex \(6\). Their remaining edges are \(04,05,15\) and \(04,15,25\), respectively. Both give crossing counts \(6,1,1\) for the displayed word. In a reduction using one random representative \(X_A\) per independent block \(A\), the pair distribution required in~\cite[Proposition 7]{wang} forces
\[
 \Pr(X_A=x)=\frac{|N(x)\cap B|}{|E(A,B)|}\qquad
 (x\in A,\ |E(A,B)|>0).
\]
Since vertex \(6\) is universal, it is a singleton. Taking \(B=\{6\}\) forces the uniform distribution on every other block \(A\). Thus between any two other blocks each vertex on a given side has the same degree across the pair. In particular vertices in a block have equal total degrees, and equal numbers of neighbors in each degree class.

For \(\g{30}\) the graph off vertex \(6\) is a four-vertex path and two isolated vertices. The two middle vertices are adjacent, so must be singletons by their degrees. Their two end neighbors must then be in different blocks. Including the isolates and vertex \(6\) gives at least six blocks. For \(\g{40}\) the graph off vertex \(6\) is a three-vertex path, an edge and an isolated vertex. The center and the isolate are singletons. The path ends have a neighbor of degree two in this induced graph, while the endpoints of the separate edge do not. The latter must be separated. Again there are at least six blocks. This rules out a direct reduction of this form to five vertices.

Both graphs have maximum cut seven. Indeed if \(r\) of the other vertices join \(6\) on its side, at most \(6-r+\min(2r,3)\le7\) edges cross. Equality holds for a single vertex of induced degree two. The general upper bound of~\cite[Theorem 26]{wang} here is \(7+1/5\), which exceeds \(169/24\) by \(19/120\). These comparisons concern particular applications of those results and leave open other possible derivations.

\section{Certifying strict gaps}\label{strict}
Upper certificates suffice for the tensor formula on 850 rows. To characterize their exact scope, we also need witnesses in the reverse direction.

\begin{lemma}[Gram domination]\label{gram}
Suppose \(d\) is a pseudometric and for some real matrix \(X\) with columns indexed by \(V\) and some \(t>0\),
\[
 (X^{\mathsf T}X)_{ij}\le t-2d_{ij}\qquad(i,j\in V).
\]
Then \(C(d)\le t\). If \(S_G(d)>tq\), then \(\km(G)>q\).
\end{lemma}
\begin{proof}
Multiply by \(\lambda_i\lambda_j\) and sum over ordered pairs. For simplex weights this gives
\[
 0\le\|X\lambda\|^2\le t-4\sum_{i<j}\lambda_i\lambda_jd_{ij}.
\]
Take the maximum in the definition of \(C\). The strict assertion follows by division, since \(S_G(d)>tq\ge0\) for our scores.
\end{proof}

For each of 101 rows the data contain an integer distance matrix, \(t\), and seven rows of \(X\). The checker verifies symmetry, the zero diagonal, nonnegativity, all triangles, the entrywise comparisons and the strict edge sum. For the 98 quadratic cases this establishes type P. The last three admit a stronger geometric obstruction.

\subsection{A three-variable check for products of stars}
We give a small calculation for the configurations from Tomar~\cite{tomar}. Write the vertices as two cliques of sizes \(p,2\), with no edges between them, and \(s\) poles adjacent to all vertices of both cliques. For \(\g{753}\), \((p,s)=(4,1)\). For \(\g{763}\) and \(\g{764}\), \((p,s)=(3,2)\), with the poles nonadjacent and adjacent respectively.

Take two metric stars, each a tree with distinct rays meeting at their origin, with the Euclidean product metric. This is a \(\cat\) space~\cite{bh}. Put the first clique on distinct rays at radius \(x\) in the first factor, and the second on distinct rays at radius \(y\) in the second factor. All unused coordinates are at the origin. Put every pole at the same point on a further ray of the second factor, at radius \(h\). Set
\[
 a=\sqrt{x^2+y^2},\qquad b=\sqrt{x^2+h^2},\qquad c=y+h.
\]
The cross distances are \(a,b,c\) in the order clique--clique, first clique--pole, second clique--pole. Thus
\begin{equation}\label{starsum}
 S_G=p(p-1)x+2y+s(pb+2c).
\end{equation}
The optional edge between poles has zero length.

For simplex weights let \(m=(u,v,w)^{\mathsf T}\) collect the total masses of the two cliques and the poles. For fixed totals the within-clique terms are largest at uniform masses, since \(\sum_{i=1}^p\lambda_i^2\ge u^2/p\), and similarly for the second clique. Cross terms depend only on the totals. Consequently the objective defining \(C(d)\) is at most \(m^{\mathsf T}U m\), where
\[
 U=\begin{pmatrix}
 4x(1-1/p)&2a'&2b'\\
 2a'&2y&2c\\
 2b'&2c&0
 \end{pmatrix},\qquad a'\ge a,\quad b'\ge b .
\]
Let \(J\) be the all-ones matrix. It suffices to prove that \(p(tJ-U)\) is positive definite, since \(m^{\mathsf T}Jm=1\). Here are all the required integers.
\begin{center}
\begin{tabular}{crrrrrrrr}
\toprule
\((p,s)\) & \(x\)& \(y\)& \(h\)& \(a'\)& \(b'\)& \(t\)& lower bound on \(S_G\)\\
\midrule
\((4,1)\)&360&325&627&485&723&1155&9766\\
\((3,2)\)&4000&2000&23000&4473&23346&26450&268070\\
\bottomrule
\end{tabular}
\end{center}
In the first row \(a=a'\), \(b=b'\). In the second, squaring gives \(4472<a<4473\) and \(23345<b<23346\). Use the lower endpoint for \(b\) in~\eqref{starsum}. The three leading principal minors of \(p(tJ-U)\) are, respectively,
\[
 (300,\ 58400,\ 1382400),\qquad
 (47350,\ 431512356,\ 117236010600).
\]
Sylvester's criterion gives \(C(d)\le t\) in both cases. Finally,
\[
 20\cdot9766>169\cdot1155,\qquad
 8\cdot268070>81\cdot26450.
\]
Thus \(\kappa\) strictly exceeds \(169/20\) and \(81/8\) in the respective rows. The compressed determinant calculation is an alternative hand check. The formal proof in \file{Census.Configuration} and \file{Census.Exceptions} uses the full seven-site configuration, encloses each distance between integers after scaling by \(10^8\), and applies Lemma~\ref{gram} with the upper endpoints in the entrywise test and lower endpoints in the edge sum.

\subsection{Where the tensor argument enters}\label{special}
For the three exceptional representatives we have the following data.
\begin{center}
\begin{tabular}{llccr}
\toprule
Graph & Structure & Word & \((x,y,z)\) in~\eqref{omega} & \(q\)\\
\midrule
\(\g{753}\)& \(K_1\vee(K_4\sqcup K_2)\)&\file{0001112}&\((5,3,3)\)&\(169/20\)\\
\(\g{763}\)& \(\overline{K_2}\vee(K_3\sqcup K_2)\)&\file{0000211}&\((8,2,2)\)&\(81/8\)\\
\(\g{764}\)& \(K_2\vee(K_3\sqcup K_2)\)&\file{0000211}&\((8,2,2)\)&\(81/8\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(\vee\) adds all edges between the two displayed graphs. Direct evaluation gives \(39^2/180=169/20\) and \(36^2/128=81/8\). For these rows the separate finite coloring check in \file{Census.Trichotomy} proves \(L\le q\). This finishes the strict comparisons with \(L\) independently of the tensor upper bounds.

The earlier results~\cite{single,earlier} show that a spectral configuration attaining the exponent satisfies \(S_G\le q\) in these cases. Their stronger constraint concerns the logarithmic price of a single binary index shared among several sites. At two sites this price is a distance. In the spectral realization the common label has price at most one on finite subsets of the relevant closed convex hull. This supplies additional constraints at moving centers, which are absent from~\eqref{mass} on the original seven sites. For example, on \(\g{753}\) the individual complete-graph bounds on the five-clique and the triangle give \(25/4+9/4=17/2\), leaving \(1/20\) to eliminate. The proof in~\cite{single} couples estimates for twelve choices of a pair and a center to eliminate the excess.

We use those results as prior theorems with their proof terms. The adapter \file{Census.Special} checks equality of adjacency relations with the previous definitions on all pairs. It applies \file{S753.tau\_753} and \file{G7.both\_graphs}. The latter receives the geometric realization, complete-graph bound and rectangular input proved in \file{Inputs}. Thus \(\tau_K=q\) for these three representatives over every field. The geometric counterexamples show precisely why substituting the mass bound on a \(\cat\) configuration for these tensor results would leave a gap.

\section{Exhaustion and transport}\label{cover}
We describe why the rowwise statements imply theorems with no catalog membership premise. The finite checks in this section use only simple graphs.

\subsection{Building the list}
A row stores the edge \(ij\) for \(i<j\) in bit \(7j+i\) of an integer mask. Positions outside the strict triangle are unused. This is separate from the packed graph6 code in the public table. To check connectedness of a representative, it suffices to assign nonnegative heights with zero at vertex zero and a neighbor of strictly smaller height at every other vertex. Iteration terminates at zero.

\begin{lemma}\label{growth}
Every connected graph on seven vertices admits an ordering in which each vertex after the first has a neighbor among earlier vertices. If the representatives at order \(r\) cover all connected graphs of that order, then their extensions by one vertex with nonempty neighborhood cover order \(r+1\).
\end{lemma}
\begin{proof}
Begin with any vertex. A nonempty proper set in a connected graph has an outgoing edge, as seen by following a path to its complement up to the first exit. Adjoin the endpoint outside the set. This constructs the ordering and shows that every prefix induces a connected graph. Given an isomorphism of the penultimate prefix to a representative, transport the last neighborhood along it. Extending the bijection by the final vertex then preserves adjacency on every pair.
\end{proof}

The certificate supplies a target row and an explicit permutation for each extension. The checker verifies bijectivity and the adjacency table. The numbers of source rows and checks are as follows.
\begin{center}
\begin{tabular}{lrrrrrrr}
\toprule
Order \(r\) &1&2&3&4&5&6&7\\
\midrule
Representatives &1&1&2&6&21&112&853\\
Extensions checked &1&3&14&90&651&7056&---\\
\bottomrule
\end{tabular}
\end{center}
For example, the last step has \(112(2^6-1)=7056\) checks. The sum is 7,815. The single-vertex base case and Lemma~\ref{growth} now prove coverage. This argument requires no prior value for the number of unlabelled graphs.

\subsection{Separating rows and locating a labelled input}
Let \(A\) be the zero-one adjacency matrix. Compute
\begin{align*}
 f_i&=\sum_j A_{ij}+8\sum_{j,k}A_{ij}A_{ik}A_{jk},\\
 b_i&=f_i+271\sum_j A_{ij}(f_j+13)^3,\qquad
 B(G)=\sum_i(b_i+15)^3.
\end{align*}
The first line records degree and twice the number of incident triangles with a scale factor. All sums commute with relabelling. In particular \(B\) is invariant. The constants are convenient for this finite list. We use no general claim about the strength of the invariant.

Let \(G_i\) be representative \(i\). A finite inverse table is checked to satisfy \(\mathrm{recover}(B(G_i))=i\) for every \(0\le i<853\). Isomorphic rows therefore have equal indices. By coverage, \(\mathrm{recover}(B(G))\) selects the unique row for every connected input of order seven. The resulting map from the indices to connected graphs on a fixed seven-element set modulo isomorphism is bijective. This proves the claimed cardinality.

\begin{proof}[Completion of the proofs of Theorems~\ref{main} and~\ref{tri}]
Let \(e:G_i\to G\) be the isomorphism just obtained. Composing the displayed coloring with \(e^{-1}\) transports each crossing count unchanged, hence \(q_i\le L(G)\). In the opposite direction pull a spectral point attaining \(\tau_K(G)\) back along \(e\). Its sum on \(G_i\) is the same and is at most \(\tau_K(G_i)=q_i\), by the upper certificates and Section~\ref{special}. By~\eqref{chain} all inequalities are equalities, and the dimension law gives the rank formula.

Pullback and pushforward also preserve \(C\), the edge sum and each of the three configuration classes. The linear and quadratic certificates prove the stated equalities, while Lemma~\ref{gram} and the two products of stars prove the strict inequalities. Counting the verified types gives \(752+98+3=853\). The geometric assertion by itself uses the three direct coloring maxima in place of their spectral upper bounds.
\end{proof}

\section{Distribution and extremizers}\label{range}
The catalog stores an integer score \(s_i\) with \(q_i=s_i/10080\). The minimum and maximum scores are \(60480\) and \(123480\). Table~\ref{distribution} gives the multiplicities by geometric type. For example, the value \(169/20\) occurs on 17 classes, of which just one has a gap on \(\cat\) configurations. The table counts isomorphism classes with weight one, irrespective of automorphism group size.

\begin{table}[htbp]\centering
\caption{Exact exponents by type in Theorem~\ref{tri}. Read down the left block and then down the right. Counts are tabulated from \file{catalog.csv}.}\label{distribution}\vspace{6pt}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{rrrrr@{\hspace{2.8em}}rrrrr}
\toprule
\(L\)& M&P&X&Total&\(L\)& M&P&X&Total\\
\cmidrule(r){1-5}\cmidrule(l){6-10}
\(6\) & 11 & 2 & 0 & 13 & \(2209/240\) & 22 & 8 & 0 & 30\\
\(121/20\) & 12 & 9 & 0 & 21 & \(75/8\) & 12 & 0 & 0 & 12\\
\(25/4\) & 6 & 5 & 0 & 11 & \(49/5\) & 2 & 0 & 0 & 2\\
\(27/4\) & 2 & 0 & 0 & 2 & \(10\) & 99 & 0 & 0 & 99\\
\(7\) & 43 & 0 & 0 & 43 & \(361/36\) & 6 & 0 & 0 & 6\\
\(169/24\) & 22 & 21 & 0 & 43 & \(121/12\) & 6 & 0 & 0 & 6\\
\(36/5\) & 13 & 9 & 0 & 22 & \(81/8\) & 30 & 6 & 2 & 38\\
\(121/16\) & 4 & 2 & 0 & 6 & \(289/28\) & 13 & 0 & 0 & 13\\
\(8\) & 90 & 0 & 0 & 90 & \(169/16\) & 4 & 0 & 0 & 4\\
\(961/120\) & 6 & 3 & 0 & 9 & \(32/3\) & 6 & 0 & 0 & 6\\
\(225/28\) & 35 & 12 & 0 & 47 & \(11\) & 42 & 0 & 0 & 42\\
\(49/6\) & 30 & 8 & 0 & 38 & \(441/40\) & 4 & 0 & 0 & 4\\
\(25/3\) & 14 & 1 & 0 & 15 & \(100/9\) & 6 & 0 & 0 & 6\\
\(169/20\) & 12 & 4 & 1 & 17 & \(361/32\) & 6 & 0 & 0 & 6\\
\(9\) & 104 & 4 & 0 & 108 & \(1369/120\) & 6 & 0 & 0 & 6\\
\(289/32\) & 25 & 0 & 0 & 25 & \(12\) & 24 & 0 & 0 & 24\\
\(64/7\) & 22 & 4 & 0 & 26 & \(49/4\) & 13 & 0 & 0 & 13\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{ends}]
Computing the image of the finite score map gives 34 elements, with the two extreme scores above. The indices attaining the lower endpoint are
\[
 0,1,3,4,8,20,23,27,31,32,215,219,225 .
\]
On each row the predicate \(s_i=60480\) is checked against the disjunction of six edges and the seven-edge triangle test in the statement. In a connected graph of order seven, six edges characterize trees. The two remaining rows are \(\g{27}\) and \(\g{225}\). All conditions are invariant under isomorphism.

The upper endpoint occurs at
\[
 719,723,724,725,726,841,846,847,848,849,850,851,852 .
\]
For each of these rows the certificate gives a bijection under which every pair from different parts of one of the two claimed templates is an edge. Conversely, \(\g{719}\) and \(\g{724}\) are the templates themselves. The defining partitions give crossing counts \(9,3,3\) and \(6,6,4\), both with score \(49/4\). Transport an attaining spectral point of the template by the spanning bijection. Each additional edge contributes a nonnegative distance, so the exponent cannot decrease. The upper endpoint for all rows forces equality. The two lists have 13 entries each.
\end{proof}

\section{Verification and reproducibility}\label{verify}
The accompanying source distribution is \file{G7-853-Lean.zip}\codedoi. It includes all row data and certificates, adapted dependencies, their licenses and verification reports. It pins Lean 4.35.0~\cite{lean} and Mathlib~\cite{mathlib}. The SHA-256 digest of the archive, split across two lines, is
\begin{center}
\file{aad2db8077d3d5efac781aa99543b1a5}\\[-2pt]
\file{b572b30ab715866f76a6ef8e586e90bb}.
\end{center}

\subsection{What the formal theorem asserts}
The entry points below are in the namespace \file{Census}. The field can live in an arbitrary universe. The vertex type is a finite type in the base universe. Decidable equality and adjacency may be supplied classically.
\begin{description}
\item[\file{seven} and \file{classification}.] The universal formula and its strengthening with a unique row. The former mentions no enumeration or choice of labels.
\item[\file{count\_classes} and \file{identify\_correct}.] The cardinality of the quotient and the inverse lookup on the adjacency invariant.
\item[\file{trichotomy} and \file{generic850}.] The exact sharpness criteria and the 850-case result independent of the three special proofs.
\item[\file{rank\_limit} and \file{field\_independent}.] The limit of roots of ranks of tensor powers and equality of the resulting exponents across fields.
\item[\file{exponent\_set}, \file{minimum\_iff}, \file{maximum\_iff} and \file{extremal\_classes}.] The exact set of values, structural tests and endpoint counts.
\item[\file{Printed.for\_each\_graph}.] The displayed fraction, edge count, representative code, transported optimal coloring, geometric tests and rank formula for any input graph satisfying the hypotheses.
\end{description}
The last theorem concerns typed entries. A separate executable comparison checks that their rendering agrees with the CSV up to line endings. The source file \file{Audit.lean} restates the conclusion through the underlying tensor definitions. The axiom audit allows only \file{propext}, \file{Classical.choice} and \file{Quot.sound}. The prose, the formatting of Table~\ref{distribution}, the reduction comparison in Section~\ref{four} and the short determinant argument are outside the formal claims.

\subsection{How to check the computation}
From the extracted archive, the following commands check integrity, recompute the three-color maxima, expand the integer certificates and enumerate all labelled graphs. They use Python 3.10 or later with its standard library.
\begin{verbatim}
python -I -S tools/verify_package.py
python -I -S tools/verify_table.py
python -I -S tools/verify_arithmetic.py
python -I -S tools/verify_labeled.py
\end{verbatim}
The coloring computation checks \(853\cdot3^7=1{,}865{,}511\) maps. A separate enumeration over \(2^{21}\) edge masks finds \(1{,}866{,}256\) connected labelled graphs. These are cross-checks of the finite data. The tensor upper bounds for type X require the prior proof terms.

For a source build, install the pinned toolchain and retain the supplied Lake manifest. The following commands build in batches, check the typed table and its application, and request a kernel replay for the main results.
\begin{verbatim}
python tools/build.py --cache --batch 1
python tools/replay.py catalog
python tools/replay.py cross
python tools/replay.py check-cross
python tools/replay.py full
\end{verbatim}
The last command targets 36 main theorems. For a combined replay including the two printed-table theorems, use the same driver with the import \file{EndToEnd} and append \file{Census.Printed.printed\_correct} and \file{Census.Printed.for\_each\_graph} to the target list. The companion script \file{replay38.py} supplies this invocation. The checker computes transitive dependencies, replays declarations into an empty kernel environment and compares them to the imported declarations. This operation can take many hours.

The archived review records separate kernel passes, a rebuild of the 110 classification modules and two table checks against previously compiled dependencies, and a declaration audit. A subsequent combined replay of 38 targets from an empty kernel environment compared all 391,340 declarations successfully. The verification supplement includes its transcript. This run used compiled proof terms and did not rebuild the whole stack from source. The replay driver uses Lean's own kernel. These tests provide neither an independently implemented type checker nor independent human refereeing.

\section{Further questions}
For seven vertices the Ptolemaic and \(\cat\) bounds are sharp on exactly the same classes. This leaves two different questions at larger orders. Can one separate these two sharpness tests on an unweighted simple graph? Can one express enough of the common-label constraints by a small system of inequalities on the original sites to recover the three exceptional upper bounds? The product examples show that inequalities valid for every \(\cat\) distance table cannot by themselves accomplish the second task.

\section*{Contributions, use of AI and availability}
Klim Rumiantsev selected and directed the project, coordinated the proof strategies and requested critical checks and formal verification. Under his direction OpenAI Codex developed the certificate searches and proof arguments, wrote the new Lean and Python code, ran the computations, examined the literature and drafted the manuscript. Full human verification of every step is not claimed. The contributions of earlier authors and the revisions used are recorded in the references and the software notices.

The article is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original software is distributed under Apache-2.0. Third-party sources retain their respective notices and licenses. The companion archive identified in Section~\ref{verify} contains \file{catalog.csv}, \file{arithmetic.json}, the formal proofs and instructions for reproducing the checks.

\end{document}